\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,microtype,enumitem}
\usepackage[margin=27mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,tikz,xcolor,xurl}
\usetikzlibrary{arrows.meta}
\definecolor{ink}{HTML}{163650}
\definecolor{sea}{HTML}{116157}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,pdfauthor={Jake Wallin},pdftitle={Improved Recognition and Separation Bounds for the Sixth Schur Number}]{hyperref}
\setlist{noitemsep,topsep=5pt,leftmargin=1.5em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\pins}{\operatorname{fix}}
\newcommand{\Fam}{\mathcal F}
\newcommand{\cat}{\mathcal K}
\newcommand{\col}{\mathcal C}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\file}[1]{\texttt{\detokenize{#1}}}
\newcommand{\lab}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\newleaf}{\clearpage}

\selectfont
\begin{document}
\thispagestyle{empty}
\noindent\textcolor{sea}{\small\sffamily\bfseries RESEARCH PREPRINT\hfill 2 JANUARY 2027}
\par\vspace{3mm}\hrule\vspace{9mm}
{\LARGE\bfseries\color{ink} Improved Recognition and Separation Bounds\\[3pt] for the Sixth Schur Number\par}
\vspace{5mm}
{\large Jake Wallin}\quad Independent Researcher\par
\vspace{6mm}
\begin{abstract}
\noindent
McKenna described 23 families of sum-free six-colourings of $[545]$.
For a proper colouring, membership in their union is equivalent to agreement, after a unit multiplication of the pattern modulo 546 and one colour permutation, with a specified pattern on 31 complementary pairs. This pattern uses 62 of the 420 entries of McKenna's test in suitable coordinates. The multiplier is determined up to sign. For each of the 20 grouped patterns in a fixed naming, a proper colouring of $[545]$ either agrees at every fixed site or disagrees at 50 or more sites. Any proper colouring of $[546]$ must disagree with each original pattern at 70 or more fixed sites of $[545]$. The previous separation bounds were 23 and 60. The proofs combine elementary implications for sums with finite branching certificates. The results neither classify all proper colourings of $[545]$ nor change a numerical bound on $S(6)$.
\end{abstract}

\section{Introduction}
A partition of an initial interval into six sum-free sets raises a structural question. If many partitions are known, what local data certify that another partition belongs to the same collection? How many entries must change to leave the collection, or to permit one more integer?

The lower-bound constructions of Chen, Zhu and Long \cite[Theorem~1]{C}, McKenna \cite{M}, and E\c{s}er \cite[Theorem~1]{E} reached 537, 538 and 545 respectively. The present objects are the 23 patterns in McKenna's Computation~16. The three statements address different uses of those same finite data.
\begin{center}\small
\begin{tabular}{@{}p{.37\linewidth}p{.33\linewidth}r@{}}
\toprule
Question & Earlier result in \cite{M} & Here\\\midrule
Membership in the union & Theorem 17, 420 sites & 62 sites\\
First positive loss in a group & Computation 22, $\ge23$ & $\ge50$\\
Loss on extending to 546 & Theorem 35, $\ge60$ & $\ge70$\\\bottomrule
\end{tabular}
\end{center}
The first comparison concerns the support of one movable pattern. The last two concern fixed sites of specified rows, counted individually.

\newleaf
\section{Definitions and comparison conventions}
Put $[n]=\{1,\ldots,n\}$ and $\col=\{0,1,2,3,4,5\}$. A word $w:[n]\to\col$ is \emph{proper} if
\[
  w(x)=w(y)=w(x+y)\quad\text{never holds for } 1\le x\le y,\quad x+y\le n .
\]
This includes $x=y$. The Schur number $S(6)$ is the largest such $n$ admitting a proper word. Write $\mathcal S_n$ for the set of proper words.

A pattern $P$ on $[545]$ has fixed sites $\pins(P)$ with prescribed labels in $\col$. Other sites are free. In the files the additional digit 6 denotes a free site. For $w$ of length 545 or 546 and $\pi\in\operatorname{Sym}(\col)$ set
\[
 d(w,\pi P)=\#\{i\in\pins(P):w(i)\ne\pi(P(i))\}.
\]
The family $\Fam(P)$ consists of $w\in\mathcal S_{545}$ with $d(w,\pi P)=0$ for some $\pi$. A free site contributes nothing, even when properness forces its colour. The distance is a count on the specified sites, not a minimum over proper completions.

Let $P_1,\ldots,P_{23}$ be the ordered rows of \file{LockedData545.lean} in \cite{SNR}, and $\cat=\bigcup_j\Fam(P_j)$. The supplement contains the actual data. The rows have between 423 and 449 fixed sites. The family union here includes all proper completions of these rows, whether or not recorded in a list. The entry at array index zero describes site 1. We use McKenna's row order even when a common naming would reorder the colours.

Let $U=(\mathbb Z/546\mathbb Z)^\times$. For $u\in U$, $D_uP$ has entry $P(ui\bmod546)$ at site $i$, preserving the free symbol. In particular a pin at $j$ is imposed at $u^{-1}j$. Units permute the nonzero residues, including nonunits. Since $546=2\cdot3\cdot7\cdot13$, there are 144 units.

\lab{Why only patterns move}
Multiplication need not preserve ordinary sums within the interval. For example, on $[3]$ the word $ABB$ is proper. Reading it at $3i\bmod4$ gives $BBA$, which fails at $1+1=2$. All propagation and distance computations here use ordinary integer sums. There is no assumption that a reindexed proper word remains proper.

\lab{Symmetry of the labels}
One global bijection acts on all sites at once. If a target matches $\pi P$ on some set, applying $\pi^{-1}$ to the whole word preserves each equality and all properness constraints. Consequently, for each fixed pattern placement we may compute with its displayed colours. In the extension problem the transformed colour of 546 still has six possibilities.

\newleaf
\section{The comparison with earlier results}
\lab{Membership}
McKenna \cite[pp.~15--17, Computations 16 and 18, Theorem 17]{M} gives a common pattern $K$ with 420 fixed positions. Its 144 dilates, allowing a colour bijection, recognize $\cat$ within $\mathcal S_{545}$. A successful multiplier for $K$ is unique even as a signed residue. Twenty multipliers occur. The theorem also excludes these placements inside any proper word of length 546.

Computation~16 gives a different test using each original pattern separately through position 131, with 99 to 118 fixed sites per row. Thus 420 is a comparison for a \emph{single} pattern acted on by units. It is not a general lower bound on the number of observations required for recognition. The shorter test below still presupposes properness and a search over placements.

McKenna's comparison using seven sites in the uniqueness argument for $K$ distinguishes viable placements given the membership hypothesis \cite{M,SNR}. It does not by itself provide a seven-site recognition theorem. The nine-pair tests in \cite{SNR} check that each colour occurs on some matched pair, a different predicate.
\lab{Separation at 545}
For three pairs of rows, McKenna groups two families into a single family of a smaller locked pattern \cite[p.~21, Computation 22]{M}. The other 17 are unchanged. In any fixed naming of any grouped row, a proper word with at most 22 disagreements has none. The computation is reported with a statement that its programs are unavailable. Section~\ref{sec:groups} identifies the merged patterns up to relabelling using their reported sizes and a maximality argument. No correctness of an unpublished program is assumed.

\lab{Separation at 546}
E\c{s}er \cite[p.~4, Theorem~2]{E} proves a distance of at least 50 on the first 539 sites for a hypothetical proper 546-word compared with the component of his 539-prefix under single-site changes through proper words. This compares a different domain and different source objects from the 50 in this paper.

McKenna \cite[p.~28, Theorems 35 and 36]{M} gives 60 losses on the fixed sites of each of the 23 original rows and, separately, lower bounds for early changes. Our numerical improvement concerns the total. The earlier result is reported with a Lean proof. The certificates below are checked by conventional programs. The numerical and foundational comparisons should be distinguished.

\lab{Dependence on prior work}
We use the published rows and the idea of disjoint forced losses from \cite{E,SNR}. We recompute the subset, family, grouping and distance implications. No list of millions of known colourings, enumerated count of completions, earlier separation bound, or hypothesis about $S(5)$ is a premise in our three proofs.

\newleaf
\section{Recognition on 31 complementary pairs}\label{sec:rec}
A complementary pair is $\{j,546-j\}$ with $1\le j\le272$. The site 273 is a singleton under reflection. Define $Q$ by imposing the same indicated label on both members of each listed pair and leaving every other site free.
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule Label & Smaller representatives $j$\\\midrule
0&191, 222, 253, 254, 255, 257, 265\\
1&3, 29, 33, 60, 101\\
2&32, 68, 130\\
3&5, 64, 97\\
4&14, 17, 18, 45, 81, 83, 111, 149, 172, 175\\
5&58, 94, 224\\\bottomrule
\end{tabular}
\end{center}
\begin{theorem}[Recognition]\label{t:recognition}
For $w\in\mathcal S_{545}$,
\[
 w\in\cat\quad\Longleftrightarrow\quad
 \exists u\in U,\ \exists\pi\in\operatorname{Sym}(\col)\quad d(w,\pi D_uQ)=0.
\]
For a member, the class $\{u,-u\}$ and the matching $\pi$ are unique.
\end{theorem}
\begin{proof}
For each $P_i$ the table in Appendix~\ref{app:rows} specifies a unit $a_i$ and a map $h_i$ such that $P_i$ contains $h_iD_{a_i}Q$ on all 62 sites. Direct comparison of the rows proves necessity. For any other unit class, compare $D_uQ$ with $P_i$ on their common fixed sites. In every case some two common sites agree in exactly one of the two labelings, so no bijection can match them. At $a_i$ all six labels occur. Comparing on the intersection is sufficient because one common proper word would give consistent equalities on all those sites. This finite comparison proves uniqueness up to sign, since $D_{-u}Q=D_uQ$.

For sufficiency normalize $\pi$ and take the representative $1\le u\le273$. Initialize the 62 required colours for each of 72 units, leaving 483 sites unrestricted. Apply the exhaustive rule in Section~\ref{sec:closure} using the recorded split sites. There are 10,550 splits, 11,095 contradiction leaves and 88 leaves forcing a whole family pattern. Every proper completion follows a branch, and a contradiction cannot lie on its path. Therefore it belongs to $\cat$.
\end{proof}
\noindent
In the zero-based naming of $K$ obtained by subtracting one from the colours in \file{common.txt}, $K$ contains $D_{199}Q$ with label map \texttt{150243}. This is a literal reduction by 358 sites after a change of coordinates. Thus a match of $D_u K$ restricts to a match of $D_{199u}Q$, and a proper word matching the short test matches some placement of $K$ by family coverage and Theorem~17 of \cite{M}. The two signs for $Q$ do not give distinct tests. Properness is essential. Set both free positions 1 and 2 of $Q$ to colour 0 and fill the rest arbitrarily. The resulting word passes the pattern test but fails at a double.

\newleaf
\section{Identifying the twenty grouped patterns}\label{sec:groups}
Call a pattern \emph{locked} if at every fixed site every alternative label would form a monochromatic sum using that site and the other retained pins. This is the stable case of the deletion rule in \cite[p.~15]{M}. All patterns used here have proper completions. Let $L(T)$ result from repeatedly removing a pin with an unblocked alternative until no such pin remains.

\begin{lemma}\label{l:greatest}
$L(T)$ is the greatest locked subpattern of $T$ by inclusion of labelled pins.
\end{lemma}
\begin{proof}
A pin in any locked subpattern has a witness against each alternative among the pins of that subpattern. While they survive, that pin cannot be removed. By induction none of them is removed. Termination follows from finiteness, and the terminal pattern is itself locked.
\end{proof}

For $(i,j)=(1,2),(7,19),(10,16)$ align $P_j$ to $P_i$ by maximizing the number of common fixed sites with equal label over all 720 permutations. Each maximizer is unique. Keep only these equal pins and apply $L$. Replace each pair by the resulting row and list the 17 other rows unchanged, in increasing order of first row index. Denote the rows by $G_1,\ldots,G_{20}$.

\begin{lemma}\label{l:group}
Each merged row has precisely the union of the two indicated families as its proper completions up to relabelling. Its family and reported size together determine the locked row up to relabelling.
\end{lemma}
\begin{proof}
Inclusion of the new pins in each aligned original proves one direction. For the converse, close domains as in Section~\ref{sec:closure}, branching first at 182 or 364 when possible. For each merged row the fresh enumeration uses two splits, one contradiction leaf and one covered leaf for each constituent. The other rows require no splits. The supplemental check also verifies disjointness of the original families by pairwise incompatibility on shared pins.

For identification, let $X_i,X_j$ be the supplied proper witnesses. Any proposed locked row of the stated size covering both must, after relabelling, be contained in the equal sites of $X_i$ and some relabelling of $X_j$. The following columns give the two largest agreement counts over all 720 choices, and the size left after peeling the unique best agreement.
\begin{center}\small
\begin{tabular}{@{}crrrr@{}}\toprule
Rows & Group & Best & Second & Locked size\\\midrule
1, 2 &1&518&395&422\\
7, 19 &6&530&410&422\\
10, 16 &9&532&409&423\\\bottomrule
\end{tabular}
\end{center}
Only the best alignment can suffice. By Lemma~\ref{l:greatest} a locked row of that size must be the entire surviving pattern. Comparison gives $G_1,G_6,G_9$, respectively, up to naming. This identifies the patterns without access to the earlier code.
\end{proof}

\newleaf
\section{Separation on the grouped patterns}
\begin{theorem}[Separation at 545]\label{t:50}
For every $w\in\mathcal S_{545}$, every $1\le r\le20$, and every $\pi\in\operatorname{Sym}(\col)$,
\[
 d(w,\pi G_r)\in\{0\}\cup[50,\infty).
\]
In particular, a proper word outside $\cat$ disagrees at 50 or more fixed sites with each grouped pattern and each original pattern in every naming.
\end{theorem}
\begin{proof}
Normalize the naming. For a row $G_r$, use the permutation of its fixed sites supplied in the proof file. If the distance is positive there is a first disagreement in that order. For each possible first site freeze its predecessors at their prescribed colours, then assign one of the five different colours at the chosen site. This partitions all targets of positive distance. In particular, later fixed sites are not assumed to agree.

The 20 rows have 8,816 fixed sites in total, hence 44,080 starting cases. The forest verification of Sections~\ref{sec:support}--\ref{sec:replay} closes every case by contradiction or a lower bound of 50, with the counts of Table~\ref{tab:counts}. This proves the dichotomy. Lemma~\ref{l:group} excludes zero for an outsider. Since each original row contains its grouped row after alignment, disagreements on those grouped pins also count against the original row in the corresponding naming. Varying the naming gives the assertion for every bijection.
\end{proof}

\lab{Which words are separated}
Suppose $w$ completes $G_r$ with matching $\pi$. A proper word $w'$ with fewer than 50 changes from $w$ satisfies $d(w',\pi G_r)<50$ and therefore completes $G_r$ with the same matching. Induction proves the same conclusion for any sequence of proper words with at most 49 changes in each step. An outsider is also at ordinary Hamming distance at least 50 from every known-family word, after any colour permutation.

This strengthens the step bound 22 in Computation~22 of \cite{M} to 49. It makes no separation claim between members of the same merged group. In particular the fact that two original patterns disagree at four common pins says nothing by itself about attainment of a four-change step between proper completions.

\lab{Nonvacuity of the dichotomy}
Every group has a proper witness in the supplement. A witness from a different group supplies a positive-distance example, since the original families are disjoint. The existence of an outsider is unnecessary for this form of the theorem.

\newleaf
\section{Extension separation}
\begin{theorem}[Separation at 546]\label{t:70}
For every proper $f:[546]\to\col$, each $1\le i\le23$, and every permutation $\pi$ of the six labels,
\[
                 d(f,\pi P_i)\ge70.
\]
Only sites through 545 enter the count.
\end{theorem}
\begin{proof}
Fix $i$ and normalize the colour names. The value $f(546)$ lies in $\col$. Start six trees for $P_i$, one for each value, with no frozen pins. The terminal assignment is free of charge. When it has colour $c$, at least one site must change in every pair $\{x,546-x\}$ labelled $c$ at both ends. Site 273 would itself have to change if prescribed $c$. The support rule in Section~\ref{sec:support} generalizes these implications to all later assignments.

The 138 trees pass the exhaustive replay with threshold 70. Each branch closes by a forbidden sum or by disjoint losses. Hence no choice of terminal colour permits a target with at most 69 disagreements.
\end{proof}
This replaces 60 in \cite[Theorem~35]{M} by 70 on exactly the same rows. A source completion can assign arbitrary letters at its free sites, since they are ignored. The assertion is conditional in the sense that a proper 546-word may not exist. It does not improve the separate claims of Theorem~36 about locations of early changes.

\begin{center}
\begin{tikzpicture}[font=\small,>=Latex,box/.style={draw=ink,rounded corners=2pt,align=center,inner sep=5pt}]
\node[box] (a) at (0,0) {Row 1, $f(546)=0$\\$P_1(103)=P_1(443)=0$};
\node[box,fill=sea!5] (b) at (-3.25,-2) {$f(103)\in\{1,2,3,4,5\}$\\five branches};
\node[box,fill=sea!5] (c) at (3.25,-2) {$f(443)\in\{1,2,3,4,5\}$\\five branches};
\draw[->] (a) -- (b);\draw[->] (a) -- (c);
\end{tikzpicture}\par\vspace{3mm}

\small\parbox{.91\linewidth}{\textbf{Figure 1.} The first recorded split of tree \file{1_0}. Since $103+443=546$, these ten branches cover all targets. A target changing both endpoints can occur on both sides. Overlap is harmless in an exclusion proof.}
\end{center}
\lab{What the first split buys}
In row 1 the fixed pins of colour 0 already contain 42 disjoint complementary pairs. These force at least 42 losses when $f(546)=0$. The first split in Figure~1 decides which site to recolour in one such support. If its new colour is $j$, sums with the original $j$-pins can force losses in that second colour. The initial 42 alone cannot certify 70.

\lab{Relationship to recognition}
A proper 546-word has a proper prefix of length 545. By Theorem~\ref{t:70} this prefix must lie outside $\cat$. Theorem~\ref{t:recognition} therefore also excludes every placement of $Q$ in such a prefix. The stronger distance conclusions require separate arguments.

\newleaf
\section{Computational proof methodology}
\subsection{Domain closure and recognition}\label{sec:closure}
Let $D_i$ be the nonempty set of remaining labels at site $i$. Initialize it to a singleton at each prescribed position and to $\col$ elsewhere. Exhaust the following implications, closing on an empty domain.
\begin{enumerate}
\item If $D_x=\{c\}$, delete $c$ at $2x$ and, for even $x$, at $x/2$.
\item If $D_x=D_y=\{c\}$ for distinct sites, delete $c$ at $x+y$ and $|x-y|$.
\end{enumerate}
Ignore sites outside the ordinary interval. Each deletion is forced by an instance of the Schur condition. The process terminates because domains only shrink. A surviving proper completion respects every deletion.

For recognition, if some original row has all of its pins already forced, with a consistent injective mapping of its labels, every remaining proper target belongs to its family. This is a covered leaf even when free sites remain unresolved. Otherwise read the split site and try every remaining colour. The independent reader requires a nonsingleton at each split. For group coverage allow only the indicated constituent rows. A branch that cannot be closed or split causes rejection. Induction on the finite tree proves coverage. A covered leaf need not have a proper extension and leaf counts do not count solutions.

\subsection{Forced losses on fixed sites}\label{sec:support}
For a distance tree let $P$ be its source row. Partial target assignments consist of frozen pins $F$ that agree and a list of explicit decisions. An explicit decision at a pin always changes it. At a free site no change is counted. For each colour $c$ let $A_c$ be the list of sites explicitly assigned $c$ in path order.

A \emph{support} is a nonempty set of pins on which every proper target consistent with the path must incur at least one loss. In a given source colour $c$ the following supports suffice. Only in-range pins with original colour $c$ are eligible.
\begin{enumerate}
\item Every explicitly changed pin is a singleton in its original colour.
\item For $x\in A_c$, each of $2x$ and integral $x/2$ gives a singleton. For distinct $a,b$ with $a+b=x$ or $|a-b|=x$, the pair $\{a,b\}$ is a support.
\item For $x,y\in A_c$, an eligible site $x+y$ or $|x-y|$ gives a singleton.
\item A pair with one frozen endpoint forces the other endpoint. A forced loss on a frozen pin closes the path.
\end{enumerate}
Each assertion follows by retaining the indicated pins and writing down the forbidden sum that would result. In rule 3, $x=y$ is allowed. A forbidden sum among explicit target assignments also closes the branch.

\newleaf
\subsection{A deterministic lower bound and split rule}
Count distinct forced singleton losses first. Then for each colour, visit the explicit assignments in order and their eligible pairs in increasing lexicographic order of $(a,b)$, $a<b$. Accept a pair if neither endpoint has been used by a singleton or an earlier accepted pair. Each accepted pair contributes one. Different source colours have disjoint pin sets. Thus the total is a lower bound even if a larger packing is possible. The specified order is part of the file interpretation because leaves have no explicit records.

When the bound is below the threshold, read one split. For a forced singleton, try its five changed colours. For a forced pair, try each endpoint in each of its five changed colours. Only unfrozen, previously undecided sites can be chosen. In the grouped proof a free site can also be selected, with all six branches. The reader checks the support justifying each split independently of the packing used for the lower bound.

\begin{lemma}
If the replay of a distance tree with threshold $b$ succeeds, every proper target satisfying its root commitments has at least $b$ disagreements.
\end{lemma}
\begin{proof}
Proceed from the leaves upwards. A contradiction leaf has no such target. A packing leaf supplies $b$ disjoint required losses or more. For an internal node, every proper target consistent with the path must choose a listed child, since it must respect the support, or assign some colour at a free site. The child conclusion therefore holds at its parent. The argument does not use a heuristic score, the existence of any unobserved child, or disjointness of the branches.
\end{proof}

\section{Finite verification and reproducibility}\label{sec:replay}
\begin{table}[h]
\centering\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Proof & Starting cases & Internal splits & Leaves\\\midrule
Recognition &72&10,550&11,183\\
Group coverage &20&6&26\\
Grouped losses &44,080&11,518,602&62,314,457\\
Extension losses &138&4,754,630&29,750,333\\\bottomrule
\end{tabular}
\caption{Replay counts. Group coverage uses fresh enumeration. The other three rows use supplied split streams. A first disagreement and its colour are a starting case, not an internal split.}\label{tab:counts}
\end{table}
\noindent
The archive includes the three streams or collections of streams, the row data and two implementations of their replay. The command \file{python3 anc/verify.py} performs both sets of checks. Appendix~\ref{app:format} specifies the format. Comparing the per-root counts is a regression check. The proofs depend on the branch and leaf predicates.
\par\smallskip
On one Linux system the two suites together took 176 seconds including compilation, before conversion to CSV. The second distance reader verified all 158 files in about 82 seconds excluding compilation. The Python driver compiles the C++17 readers locally. See \file{anc/index.json} for requirements and checksums.

\newleaf
\section{Implications and open questions}
The support of a successful recognition test is small relative to that of the original rows. The losses in Theorems~\ref{t:50} and~\ref{t:70} concern much larger sets. In particular, 70 is not a bound on disagreements with the 62 entries of $Q$. Nor is 62 a bound on the number of queries needed to reject an arbitrary input across all placements.

A single broken pin can defeat one literal placement. That observation alone gives no quantitative lower bound of 50. The grouped theorem controls proper words whether or not they extend. It would give only the grouped bound for a proper extendible prefix already known to be outside $\cat$. Conversely, the extension theorem restricts only prefixes that extend. Neither distance calculation supplies the sparse recognition equivalence.

It remains open here whether fewer pairs suffice, whether any proper word of length 545 lies outside the catalogue, and whether any proper word of length 546 exists. No attainment claim is made for 50 or 70. A useful verification project would be to formalize the two forest readers and their soundness, or to translate the forests to an independently checkable proof calculus.

\section{Limitations}
The finite parts are computer-assisted. The two readers in each case share a mathematical specification, data and branch streams. They were produced in the same AI-assisted project. The checks do not have the status of a theorem proved in a small trusted kernel or of an external replication. Original Lean developments are cited for comparison and were not rebuilt. The earlier source's numerical counts of completions play no role.

The comparison with published work is limited to the versions identified here. No assertion of priority is intended. A statement about an unknown 546-colouring cannot establish its existence, and a lower bound on required changes does not disprove its existence.

\section{AI assistance and responsibility}\label{sec:ai}
Jake Wallin set the research objective, directed changes of emphasis, selected the three claims for examination and requested independent scrutiny. An OpenAI coding assistant generated mathematical arguments, algorithms, programs, verification routines and the manuscript, ran computations, and examined the sources. E\c{s}er's and McKenna's earlier ideas are credited above. Agreement between programs is computational evidence, with the finite proofs specified here for inspection.

The assistant ran the reported computational checks. The two implementations provide cross-checks within the same project.

\newleaf
\appendix
\section{Placement and row audit}\label{app:rows}
In the table, $u_i$ is the unit for $K$ reported in \cite{data}. Put
$a_i=\min(r_i,546-r_i)$ where $r_i=199u_i\bmod546$. A string such as
\texttt{523104} lists the images of $0,1,2,3,4,5$ in order. The map $h_i$ is from $Q$ to $P_i$. The last column maps $P_i$ to the supplied complete witness $X_i$.
\begin{center}\small
\begin{tabular}{@{}rrrrrcc@{}}
\toprule
Row & Group & Pins & $u_i$ & $a_i$ & $h_i$ & Witness map\\\midrule
1 & 1 & 440 & 85 & 11 & \texttt{523104} & \texttt{254301} \\
2 & 1 & 444 & 85 & 11 & \texttt{523104} & \texttt{254301} \\
3 & 2 & 438 & 277 & 23 & \texttt{352014} & \texttt{523104} \\
4 & 3 & 423 & 1 & 199 & \texttt{150243} & \texttt{315024} \\
5 & 4 & 442 & 433 & 101 & \texttt{105423} & \texttt{412053} \\
6 & 5 & 446 & 145 & 83 & \texttt{254103} & \texttt{251034} \\
7 & 6 & 443 & 493 & 173 & \texttt{321405} & \texttt{234150} \\
8 & 7 & 445 & 187 & 85 & \texttt{231405} & \texttt{231450} \\
9 & 8 & 444 & 55 & 25 & \texttt{453012} & \texttt{520314} \\
10 & 9 & 447 & 205 & 155 & \texttt{023514} & \texttt{124305} \\
11 & 10 & 446 & 421 & 241 & \texttt{325014} & \texttt{524103} \\
12 & 11 & 444 & 73 & 215 & \texttt{054312} & \texttt{120534} \\
13 & 12 & 446 & 373 & 29 & \texttt{403521} & \texttt{402315} \\
14 & 13 & 449 & 487 & 271 & \texttt{125034} & \texttt{514203} \\
15 & 14 & 447 & 445 & 103 & \texttt{452310} & \texttt{023514} \\
16 & 9 & 448 & 205 & 155 & \texttt{023514} & \texttt{124305} \\
17 & 15 & 446 & 331 & 197 & \texttt{541023} & \texttt{532041} \\
18 & 16 & 445 & 349 & 109 & \texttt{124035} & \texttt{514230} \\
19 & 6 & 445 & 493 & 173 & \texttt{431205} & \texttt{235410} \\
20 & 17 & 449 & 25 & 61 & \texttt{421350} & \texttt{034512} \\
21 & 18 & 446 & 61 & 127 & \texttt{123045} & \texttt{514320} \\
22 & 19 & 446 & 355 & 211 & \texttt{312045} & \texttt{543120} \\
23 & 20 & 447 & 319 & 145 & \texttt{153402} & \texttt{210354} \\ 
\bottomrule
\end{tabular}
\end{center}
The signs for $Q$ are interchangeable. The 20 different $a_i$ are exactly the unit classes with a covered leaf in the recognition proof. The witnesses certify that each occurs. The test for $P_4$ against $K$ requires care. Sites 182, 202, 441 and 524 are pinned in $K$ and free in $P_4$ \cite[p.~16]{M}. Trying all six colours independently at each of these sites and closing domains rules out every value except 1, 4, 4 and 0, respectively (see \file{anc/examples.py}). The 62 new pins lie in $P_4$ directly.

Each supplied word is checked by 74,256 unordered summand pairs, including 272 doubles, and separately by differences of same-colour sites. The independent file of E\c{s}er's digits \cite{E,data} is an additional positive control for row 11 with $K$-unit 421.

\newleaf
\section{File format and trusted operations}\label{app:format}
The folder \file{anc/} contains \file{patterns.json} with rows, groups, short pattern and witnesses. Digits $0$--$5$ denote colours and 6 denotes a free site. The optional \file{sources.py} compares the original Lean lists and external example. The verifier restores the following streams from JSON and CSV, then checks each SHA-256 digest before replay.

\lab{Recognition}
From \file{recognition.json}, \file{steps} is a preorder stream of unsigned two-byte little-endian positions, in increasing representative order. Children are tried in increasing colour order after closure. The ledger \file{branches} gives the unit, zero status, internal splits and covered leaves. Exhaustion of each root and the final end of file are checked.

\lab{Distance}
In row order within each CSV series, $(a,0)$ in a G file starts a first-disagreement block of \file{gproof50/r} with a two-byte site $a$. Its five trees follow in increasing new-colour order. Each pin occurs as a root once, and becomes frozen after its five trees. In a P file, $(0,c)$ opens \file{proof/i_c} with $f(546)=c$ for row $i$. Inside both formats a split is $a+1024b$ in three little-endian bytes. Equal endpoints denote a forced pin, or an unpinned decision in the grouped calculation. For unequal endpoints try $a$, then $b$, each in increasing new-colour order. The reader infers leaf boundaries and requires exact exhaustion.

The historical reader enumerates triples by $x+y+z=2\max(x,y,z)$ and refreshes the affected colours. The new reader enumerates ordinary sums and rebuilds all six charges. The historical recognition reader uses shifted bit sets. Its counterpart uses incident constraints on a queue. All rely on correct parsing, sufficient integer widths, toolchain execution and the analytical soundness arguments. No SAT oracle or unverified negative search log is used.

\end{document}